\documentclass[11pt,a4paper,leqno]{amsart}
\usepackage[a4paper,textwidth=6.32in,textheight=9.65in,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{microtype}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Monotonicity of plethysm coefficients under row and column additions},
 pdfauthor={Qianyi Ye, Jiayi Guo},
 pdfkeywords={plethysm, Schur functions, highest weight vectors, Schur-Weyl duality}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{circlemultiplytext}{2A02}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{tildewide}{02DC}
\fi

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\g}{\mathfrak g}
\newcommand{\gl}{\mathfrak{gl}}
\newcommand{\Sy}{\mathfrak S}
\newcommand{\Sch}{\mathbb S}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\texttt{#1}}}

\title[Monotonicity of plethysm coefficients]{Monotonicity of plethysm coefficients\\
under row and column additions}
\author{Qianyi Ye, Jiayi Guo}
\date{}

\begin{document}

\begin{abstract}
Fix a nonempty inner partition and cut its diagram vertically into
a left part $L$ and a right part $R$. We prove that a plethysm
coefficient cannot decrease under the following operation. Adjoin the
rows of $L$ to the partition indexing the constituent, reorder the rows
and add $R$ componentwise. At the same time, add a box to the first row
of the outer partition if $|L|$ is even, or to its first column if
$|L|$ is odd. We realize the coefficients as dimensions of joint highest
weight spaces in a supersymmetric algebra. Multiplication by an even
generator gives the required injection. For one-row inner partitions,
we also prove the monotonicity conjecture of Law and Okitani for ordinary
partitions. Their formula for each term reverses the two operations
on the constituent.
For the inner partition $(2)$ we obtain the inequality of Bessenrodt,
Bowman and Paget for every pair of partitions except the empty pair.
\end{abstract}
\maketitle

\section{Introduction}

For partitions $\nu,\mu$ and $\lambda$, write
\[
 p_{\nu,\mu}^{\lambda}=\langle s_\nu\circ s_\mu,s_\lambda\rangle
\]
for the coefficient of $s_\lambda$ in the plethysm $s_\nu\circ s_\mu$
of Schur functions. We allow empty partitions. We add partitions
componentwise, padding with zeros,
and write $\lambda\sqcup\eta$ for the partition obtained by combining
and sorting their parts.

Bessenrodt, Bowman and Paget \cite[Conjecture~1.2]{BBP} conjectured that
\begin{equation}\label{eq:bbp}
 p_{\nu,(2)}^\lambda
 \ \le\ p_{\nu\sqcup(1),(2)}^{(\lambda+(1))\sqcup(1)} .
\end{equation}
Corollary~\ref{cor:bbp} proves \eqref{eq:bbp} for every pair except
$(\varnothing,\varnothing)$. Under our convention $s_\varnothing=1$,
the two sides for this pair are $1$ and
$\langle s_{(2)},s_{(1,1)}\rangle=0$, respectively.

Law and Okitani \cite[Proposition~5.3]{LO1} proved that iterating
the operation in \eqref{eq:bbp} gives an eventually constant sequence.
They extended this stability result to inner partitions $(m)$ and
skew shapes in the other two positions \cite{LO2}.
Corollary~\ref{cor:lo} proves their conjecture that for ordinary
partitions these sequences are weakly increasing. Our main result,
Theorem~\ref{thm:main}, applies to every nonempty inner partition.

Fix a nonempty partition $\mu$ of $m$ and an integer $0\le d\le\mu_1$.
Write $L$ and $R$ for the two partitions obtained by cutting $\mu$ after
column $d$. Thus
\[
 L_i=\min(\mu_i,d),\qquad R_i=(\mu_i-d)_+,\qquad x_+=\max(x,0).
\]
Put $a=|L|$ and $b=|R|$. For integers $j\ge0$ define
\begin{equation}\label{eq:sequence}
 \lambda[j]=(\lambda\sqcup L^{\sqcup j})+jR,\qquad
 \nu[j]=
 \begin{cases}
   \nu+(j) & \text{if $a$ is even},\\
   \nu\sqcup(1^j) & \text{if $a$ is odd}.
 \end{cases}
\end{equation}
Here $L^{\sqcup j}$ consists of $j$ copies of the parts of $L$,
and $(jR)_i=jR_i$. We omit zero parts and write $\ell(\rho)$ for the
number of positive parts of $\rho$.

\begin{theorem}[Row and column additions]\label{thm:main}
For every pair of partitions $\nu,\lambda$ and every $j\ge0$,
\[
 p_{\nu[j],\mu}^{\lambda[j]}
 \ \le\ p_{\nu[j+1],\mu}^{\lambda[j+1]} .
\]
\end{theorem}

For $\mu=(4,3,1)$ and $d=2$ we have $L=(2,2,1)$, $R=(2,1)$ and $a=5$. Thus
\[
 p_{\nu,(4,3,1)}^\lambda
 \ \le\
 p_{\nu\sqcup(1),(4,3,1)}^{(\lambda\sqcup(2,2,1))+(2,1)} .
\]
At $d=0$ we recover Brion's inequality
$p_{\nu,\mu}^{\lambda}\le p_{\nu+(1),\mu}^{\lambda+\mu}$
\cite[\S3.1]{Brion}. Write $\alpha'$ for the conjugate of $\alpha$
and put $t_c\alpha=\alpha$ for $c$ even and $t_c\alpha=\alpha'$ for
$c$ odd. The other endpoint $d=\mu_1$ follows by applying Brion's
inequality to the right-hand side of the conjugation identity
\cite[Lemma~2.2]{dBPW}
\[
 p_{\nu,\mu}^{\lambda}=p_{t_m\nu,\mu'}^{\lambda'}.
\]

Montagard \cite[Theorem~2.1(i)]{Montagard} proved monotonicity under
componentwise addition of fixed weights to the outer and constituent
labels when the increments arise from a Borel-stable flag in the inner
representation. For outer increment $(1)$ the flag consists of the
highest weight line, so the constituent increment is $\mu$.
For $0<d<\mu_1$ both $\ell(\lambda[j])$ and $\lambda[j]_1$ tend to
infinity. Thus neither $\lambda[j]$ nor its conjugate is obtained by
repeated componentwise addition of a fixed partition.

Theorem~\ref{thm:main} proves a special case of Paget and Wildon's
conjecture \cite[Conjecture~1.3]{PW}. It gives monotonicity for the main
sequence in their signed outer stability theorem \cite[Theorem~1.2]{PW}
when the inner shape is straight and the tableau family has size one.
For $|\lambda|=m|\nu|$ their theorem gives eventual constancy.
By their Lemmas~4.13 and~4.17 and Example~6.3, the strongly maximal
signed weights are precisely $(L',R)$ as $d$ varies. In their notation,
$\lambda\oplus j(L',R)=(\lambda\sqcup (jL')')+jR=\lambda[j]$
since $(jL')'=L^{\sqcup j}$, and the sign $(-1)^a$ gives $\nu[j]$ as
in \eqref{eq:sequence}.
When $\nu=\lambda=\varnothing$, all the coefficients are $1$
by the formula following their Remark~14.3.

Law and Okitani \cite[Conjecture~4.2 in the preprint version]{LO2}
index $A_{u,m}(\lambda,\nu)$ by $j\ge1$. To form $\gamma_j$ below,
they add $uj$ to the first row of $\lambda$ \emph{before} adjoining
$j$ parts of size $m-u$. Applying the rule for $j=1$ repeatedly need
not give $\gamma_j$. For any nonempty $\mu$, Proposition~\ref{prop:reverse}
proves monotonicity for the coefficients indexed by
$(\lambda+jR)\sqcup L^{\sqcup j}$ unless
$j=0$, $\nu=\lambda=\varnothing$ and $0<d<\mu_1$.

\begin{corollary}[Law--Okitani conjecture]\label{cor:lo}
Let $m,u$ be integers with $m\ge1$ and $0\le u\le m$, and put
$d=m-u$. For partitions $\nu,\lambda$ and $j\ge0$ set
\[
 \beta_j=
 \begin{cases}
   \nu+(j) & \text{if $m+u$ is even},\\
   \nu\sqcup(1^j) & \text{if $m+u$ is odd},
 \end{cases}
 \qquad
 \gamma_j=(\lambda+(uj))\sqcup(d^j).
\]
Then $p_{\beta_j,(m)}^{\gamma_j}$ is weakly increasing for $j\ge1$.
The comparison from $j=0$ to $j=1$ also holds unless
$\nu=\lambda=\varnothing$ and $0<u<m$.
\end{corollary}

\begin{corollary}[Bessenrodt--Bowman--Paget conjecture]\label{cor:bbp}
The only exception to \eqref{eq:bbp} is $(\varnothing,\varnothing)$.
\end{corollary}

\begin{proof}
For $m=2$ and $u=1$ we have $\beta_1=\nu\sqcup(1)$ and
$\gamma_1=(\lambda+(1))\sqcup(1)$. Apply Corollary~\ref{cor:lo} at
$j=0$ and recall the calculation following \eqref{eq:bbp}.
\end{proof}

For one-row outer partitions, de Boeck, Paget and Wildon \cite{dBPW}
obtain inequalities by multiplying highest weight vectors in a
polynomial algebra. When $|\lambda|=m|\nu|$ and
$p_{q\alpha,\mu}^{q\gamma}=1$ for every $q\ge1$, Pelletier \cite{Pel}
uses multiplication of sections to compare
$p_{\nu+j\alpha,\mu}^{\lambda+j\gamma}$ for successive $j$.
We use the first $d$ column heights and the remaining row lengths as
coordinates of a highest weight for a general linear Lie superalgebra.
In a supersymmetric algebra, odd generators square to zero. We choose
the parity of an auxiliary space to make the multiplier
an even generator. Together with the sign of a block permutation, this
choice determines which operation on $\nu$ occurs in \eqref{eq:sequence}.

\section{Highest weights and plethysm coefficients}\label{sec:weights}

For a partition $\rho$, put
\[
 h_d(\rho)=\bigl(\rho'_1,\ldots,\rho'_d\mid
           (\rho_1-d)_+,(\rho_2-d)_+,\ldots\bigr).
\]
These lists form the $d$-decomposition of Paget and Wildon
\cite[Definition~6.1]{PW}. They determine $\rho$ by specifying the
first $d$ columns and the diagram to their right. In particular,
$h_d(\mu)=(L'\mid R)$. The order in \eqref{eq:sequence} gives
\begin{equation}\label{eq:add}
 h_d(\lambda[j])=h_d(\lambda)+j h_d(\mu).
\end{equation}
If $\lambda$ contains the rectangle $(d^{\ell(R)})$, then \eqref{eq:add}
holds in either order by \cite[Lemma~8.6]{PW}.

For arbitrary $\lambda$, adjoining $j$ copies of $L$ adds $jL'$ to
the first list and leaves the second unchanged. If $j>0$ and $d>0$,
the resulting diagram contains the rectangle, since $L_i=d$ whenever
$R_i>0$. Adding $jR$ now changes only the second list. For $j=0$ or
$d=0$ the identity follows directly.

\subsection{A reduction by column removal}
For certain interior cuts, Theorem~\ref{thm:main} follows from
Brion's inequality and the row removal identity of de Boeck, Paget
and Wildon \cite[Theorem~1.1]{dBPW}. For the case of positive
multiplicity, see also Brion \cite[pp.~363--364]{Brion}.
Suppose that $0<d<\mu_1$, $k=|\nu|$, $|\lambda|=mk$ and
\[
 \lambda'_c=k\mu'_c\qquad(1\le c\le d).
\]
Set $\xi_i=(\lambda_i-d)_+$. We claim that
\[
 p_{\nu[j],\mu}^{\lambda[j]}=p_{t_a\nu+(j),R}^{\xi+jR}
 \qquad(j\ge0).
\]
Indeed, for $j=0$ we have
\[
 p_{\nu,\mu}^{\lambda}
 =p_{t_m\nu,\mu'}^{\lambda'}
 =p_{t_m\nu,R'}^{\xi'}
 =p_{t_a\nu,R}^{\xi}.
\]
For $k>0$ the middle equality follows by removing the first $d$ rows
of $\mu'$ and $\lambda'$ successively.
At step $c$ the row of length $\mu'_c$ is a longest remaining row of
the inner partition and the corresponding row of the constituent
has length $k\mu'_c$. Thus the two remaining sizes are still in
the ratio $1:k$, and $R\ne\varnothing$ ensures that the inner
partition stays nonempty. For $k=0$ both sides are $1$. The last equality
uses conjugation and $t_b t_m=t_a$, since $m=a+b$. By \eqref{eq:add}, the first $d$
columns of $\lambda[j]$ have heights $(k+j)\mu'_c$ and the remaining
diagram is $\xi+jR$. The same argument gives the claim since
$t_a(\nu[j])=t_a\nu+(j)$. Brion's inequality now applies with inner
partition $R$.

\subsection{Tensor powers}
All vector spaces are over $\C$. To compare consecutive terms starting
at $j$, put $n=|\nu|+j$ and fix $r\ge m(n+1)$ and $s\ge n+1$.
Let $V=\C^{d\mid r}$, with the $d$ even basis vectors preceding the $r$
odd ones, and put $\g=\gl(V)$. We use upper triangular matrices for
highest weights. Write $|v|$ for the parity of a homogeneous vector.
On tensor powers of $V$, adjacent transpositions act by
\[
 u\otimes v\longmapsto (-1)^{|u||v|}v\otimes u .
\]
The action of a homogeneous $X\in\g$ on the $i$th factor has sign
$(-1)^{|X|\sum_{t<i}|v_t|}$, and the sum over $i$ commutes with the
symmetric group action.

Let $0\le N\le m(n+1)$, with $V^{\otimes0}=\C$ and $\Sy_0=\{1\}$.
For $\theta\vdash N$ let $[\theta]$ denote the complex Specht module,
placed in even degree. Including maps of both parities, set
\[
 D_\rho=\Hom_{\Sy_N}([\rho'],V^{\otimes N})\qquad(\rho\vdash N).
\]
By Sergeev's version of Schur--Weyl duality \cite[Theorem~3.1]{CW},
\begin{equation}\label{eq:sergeev}
 V^{\otimes N}\cong\bigoplus_{\rho\vdash N}[\rho']\otimes D_\rho,
 \qquad D_\rho\text{ irreducible of highest weight }h_d(\rho).
\end{equation}
For $N=0$ this is immediate. For $N>0$ the hook condition on the
label $\rho'$ is $\rho'_{d+1}\le r$,
which holds by the choice of $r$. The second list in $h_d(\rho)$ has
$r$ coordinates after padding with zeros. For $d=0$ the signed action
is the ordinary action tensored with $\sgn_N$, so \eqref{eq:sergeev}
also follows from ordinary Schur--Weyl duality.

Each $D_\rho$ has a unique highest weight line. To see this, any
nonzero homogeneous weight vector killed by the strictly upper triangular
matrix units generates the irreducible module. Reordering products of
matrix units by the supercommutator relations shows that the module
is spanned by products of strictly lower triangular units applied to
that vector. Every nonempty such product lowers the weight in
lexicographic order if its value is nonzero. Thus the given vector
spans the top weight space. In the tensor model the parity of a
weight space is the sum of its last $r$ coordinates modulo two, since
this sum counts the odd letters. In particular the highest weight
line of $Y=D_\mu$ has parity $b\bmod 2$.

\subsection{The block action}
The symmetric group acts on $Y^{\otimes k}$ by signed permutations.
Recall that $[\alpha]\otimes\sgn_k^c\cong[t_c\alpha]$ for $\alpha\vdash k$.

\begin{lemma}\label{lem:block}
For $k\in\{n,n+1\}$ there is an isomorphism of $\g\times\Sy_k$-modules
\[
 Y^{\otimes k}\cong
 \bigoplus_{\substack{\rho\vdash mk\\\alpha\vdash k}}
 \left(D_\rho\otimes[t_m\alpha]\right)^{\oplus p_{\alpha,\mu}^{\rho}} .
\]
\end{lemma}

\begin{proof}
For $k=0$ both sides are the trivial module. Let $k>0$ and let
$K=(\Sy_m)^k$ act within $k$ consecutive blocks of size $m$.
For $\eta\vdash m$ and $\theta\vdash mk$ write
\[
 C_{\eta,\theta}=\Hom_K([\eta]^{\otimes k},[\theta]).
\]
The group $\Sy_k$ acts on a map by permuting the blocks in its target
and applying the inverse permutation to the factors in its source.
The usual wreath product description of plethysm gives
\begin{equation}\label{eq:ordinary}
 C_{\mu,\rho}\cong
 \bigoplus_{\alpha\vdash k}[\alpha]^{\oplus p_{\alpha,\mu}^\rho}.
\end{equation}
To see this, let $F$ be an ordinary vector space of dimension at least
$mk$ and write $\Sch_\eta$ for the Schur functor indexed by $\eta$.
Applying ordinary Schur--Weyl duality to each block and then to the full
tensor power gives
\[
 \begin{aligned}
 (\Sch_\mu F)^{\otimes k}
   &\cong\Hom_K([\mu]^{\otimes k},F^{\otimes mk})\\
   &\cong\bigoplus_{\rho\vdash mk}\Sch_\rho F\otimes C_{\mu,\rho}
 \end{aligned}
\]
as $\GL(F)\times\Sy_k$-modules.
Taking $\Hom_{\Sy_k}([\alpha],-)$ on the left gives
$\Sch_\alpha(\Sch_\mu F)$, of character $s_\alpha\circ s_\mu$.
The characters $s_\rho$ are linearly independent in this dimension,
proving \eqref{eq:ordinary}.

Similarly, by \eqref{eq:sergeev},
\[
 Y^{\otimes k}\cong \Hom_K([\mu']^{\otimes k},V^{\otimes mk})
 \cong\bigoplus_{\rho\vdash mk} D_\rho\otimes C_{\mu',\rho'} .
\]
In the first isomorphism $\bigotimes_i f_i$ acts on $\bigotimes_i u_i$
by sending it to $\bigotimes_i f_i(u_i)$ without a sign, since
$[\mu']$ is purely even. For homogeneous $f_i$ the total parity in
block $i$ is $|f_i|$. Thus the tensor action of $\g$ is preserved,
and exchanging two adjacent blocks gives the sign
$(-1)^{|f_i||f_{i+1}|}$ required on $Y^{\otimes k}$.

On $K\rtimes\Sy_k$ the sign of a permutation of $mk$ letters is
\[
 \sgn_{mk}(g_1,\ldots,g_k;\sigma)=
 \left(\prod_{i=1}^k\sgn_m(g_i)\right)\sgn_k(\sigma)^m .
\]
Indeed, an adjacent block interchange is a product of $m$ transpositions.
On replacing $[\mu]$ and $[\rho]$ by their conjugate labels, the
product of the $k$ internal signs occurs in both arguments of $\Hom_K$
and cancels. The sign lines in the source are even, so permuting
them contributes no further sign. Hence
$C_{\mu',\rho'}\cong C_{\mu,\rho}\otimes\sgn_k^m$.
The lemma follows from \eqref{eq:ordinary}.
\end{proof}

\section{Multiplication by a highest weight vector}

Let $W=\C^s$ with ordered basis $w_1,\dots,w_s$. Give every basis vector
of $W$ parity $b\bmod 2$, so $\GL(W)$ is an ordinary general linear
group. Form the supersymmetric algebra
\[
 A=\Sym_{\mathrm{sup}}(Y\otimes W)=\bigoplus_{k\ge0} A_k .
\]
This is the tensor algebra modulo the relations
$uv=(-1)^{|u||v|}vu$ on homogeneous generators. The actions of $\g$
and $\gl(W)$ extend by the super Leibniz rule. For weights $\xi$ and
$\zeta$, let $H_k(\xi,\zeta)$ be the subspace of $A_k$ of joint weight
$(\xi,\zeta)$ killed by all strictly upper triangular matrix units
on both sides.

\begin{proposition}\label{prop:mult}
For $k\in\{n,n+1\}$, $\rho\vdash mk$ and $\alpha\vdash k$,
\begin{equation}\label{eq:dimension}
 \dim H_k(h_d(\rho),t_a\alpha)=p_{\alpha,\mu}^{\rho}.
\end{equation}
\end{proposition}

\begin{proof}
In degree $k$ the relations identify each tensor with its image
under any signed adjacent transposition. Averaging over $\Sy_k$ identifies
this quotient with the invariants. Regrouping the factors gives
\[
 A_k\cong
 \bigl(Y^{\otimes k}\otimes W^{\otimes k}\bigr)^{\Sy_k},
\]
where the action is diagonal. On a tensor with homogeneous factors $y_i\otimes u_i$
the regrouping has sign
$(-1)^{b\sum_i(i-1)|y_i|}$, obtained by moving the $W$-factors
to the right. For an adjacent interchange the exponent changes by
$b(|y_i|+|y_{i+1}|)$ modulo two, leaving the sign
$(-1)^{|y_i||y_{i+1}|+b}$ of the two separate interchanges.
For $X\in\g$ homogeneous acting in position $i$, the change
$b(i-1)|X|$ cancels the contribution of the preceding $W$-factors
to the action sign. Thus the identification respects both Lie actions.

The action on $W^{\otimes k}$ is the ordinary permutation action
twisted by $\sgn_k^b$. Hence Schur--Weyl duality gives
\[
 W^{\otimes k}\cong
 \bigoplus_{\gamma\vdash k}[t_b\gamma]\otimes\Sch_\gamma W
\]
as a module for $\Sy_k\times\GL(W)$. The ordinary Schur module
$\Sch_\gamma W$ on the underlying vector space of $W$ is placed in
parity $bk\bmod 2$, that of $W^{\otimes k}$, and the Specht factor is
even. All labels occur since $s\ge k$. By Lemma~\ref{lem:block} and
self-duality of Specht modules, the space of diagonal invariants in
$[t_m\alpha]\otimes[t_b\gamma]$ is one-dimensional if $t_m\alpha=t_b\gamma$
and zero otherwise. Since $m=a+b$, this equality is equivalent to
$\gamma=t_a\alpha$. Hence
\[
 A_k\cong
 \bigoplus_{\substack{\rho\vdash mk\\\alpha\vdash k}}
 \bigl(D_\rho\otimes\Sch_{t_a\alpha}W\bigr)^{\oplus p_{\alpha,\mu}^{\rho}}
\]
as a module for the two Lie actions. The parity shift is on the
right, so every $X\in\g$, including each odd matrix unit, acts on the
left factor by $X(v\otimes w)=Xv\otimes w$.

Expanding in a basis of each factor in turn shows that the common
kernel of the raising operators in each copy of
$D_\rho\otimes\Sch_{t_a\alpha}W$ is the tensor product of the two
highest weight lines. Since $h_d$ and $t_a$ are injective,
taking ordinary dimensions gives \eqref{eq:dimension}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Both coefficients vanish by homogeneity if $|\lambda|\ne m|\nu|$.
Otherwise take $n,r,s$ as in Section~\ref{sec:weights}.
Choose a nonzero highest weight vector $y$ of $Y$ and put
\[
 z=y\otimes w_1\in A_1 .
\]
The two factors have the same parity, so $z$ is even.
It has joint highest weight $\chi=(h_d(\mu),(1))$.

To check injectivity, extend $z$ to a homogeneous basis of $Y\otimes W$.
The defining relations identify $A$, by multiplication, with the tensor
product of the polynomial algebra on the even basis vectors and the
exterior algebra on the odd ones. The inverse sends each basis vector
to the corresponding generator in its own factor. In particular $A$ is
free over $\C[z]$, so multiplication by $z$ is injective.

For any raising operator $X$ and any diagonal element $T$ of
$\g\oplus\gl(W)$, the Leibniz rule gives
\[
 X(zf)=zX(f),\qquad T(zf)=\chi(T)zf+zT(f).
\]
By \eqref{eq:add} and $t_a(\nu[j])=t_a\nu+(j)$, multiplication by $z$
therefore restricts to
\[
 H_n\bigl(h_d(\lambda[j]),t_a(\nu[j])\bigr)
 \ \lhook\joinrel\longrightarrow\
 H_{n+1}\bigl(h_d(\lambda[j+1]),t_a(\nu[j+1])\bigr).
\]
Taking dimensions and applying Proposition~\ref{prop:mult} proves the theorem.
\end{proof}

\subsection*{The quadratic case}
Take $\mu=(2)$ and $d=1$. Let $e$ be the even basis vector of $V$
and $f$ its first odd basis vector. In the $(-1)$-eigenspace
$Y$ of the signed transposition on $V^{\otimes2}$,
\[
 y=e\otimes f-f\otimes e
\]
is an odd highest weight vector. The only raising matrix unit that
can act nontrivially on either term sends $f$ to $e$, and the two
contributions cancel. Here $W$ is purely odd, so $y\otimes w_1$ is a
polynomial variable. Its weight adds one to each of the first two
entries of $h_1(\lambda)=(\ell(\lambda)\mid(\lambda_1-1)_+,\ldots)$
and one to the first part of $\nu'$. This gives the two changes
in \eqref{eq:bbp} for $\lambda\ne\varnothing$.

\subsection*{The order of the additions}
In Corollary~\ref{cor:lo} we add $jR$ before adjoining the copies of $L$.
The two operations need not commute. For instance, if $\mu=(3)$,
$d=2$ and $\lambda=(1,1,1)$, then
\[
 (\lambda\sqcup L)+R=(3,1,1,1),\qquad
 (\lambda+R)\sqcup L=(2,2,1,1).
\]
We shall see that, in positive degree, every row to which we add a
part of $R$ already has more than $d$ boxes if the current coefficient
is nonzero.

\begin{proposition}\label{prop:reverse}
Put $\widetilde\lambda[j]=(\lambda+jR)\sqcup L^{\sqcup j}$.
For every $j\ge0$ we have
\[
 p_{\nu[j],\mu}^{\widetilde\lambda[j]}
 \ \le\ p_{\nu[j+1],\mu}^{\widetilde\lambda[j+1]}
\]
unless $j=0$, $\nu=\lambda=\varnothing$ and $0<d<\mu_1$.
In this case the two coefficients are $1$ and $0$, respectively.
\end{proposition}

\begin{proof}
Put $\tau=\widetilde\lambda[j]$ and $k=|\nu|+j$. If the left-hand
side vanishes there is nothing to prove. Suppose it is positive, so
$|\tau|=mk$ by homogeneity.

First let $k>0$. By \eqref{eq:ordinary} there is a nonzero
$(\Sy_m)^k$-equivariant map from $[\mu]^{\otimes k}$ to the
restriction of $[\tau]$. It is injective since the source is
irreducible for the direct product. Hence the restriction of $[\tau]$
to the first block contains $[\mu]$. The branching rule, applied
successively from $\Sy_{mk}$ to $\Sy_m$, gives $\mu\subseteq\tau$.

Set $P=\lambda+jR$ and $q=\ell(R)$. For $1\le i\le q$ we have
$\tau_i\ge\mu_i>d$. As every part of $L$ is at most $d$, the first
$q$ parts of $\tau=P\sqcup L^{\sqcup j}$ come from $P$ and are
unchanged by adjoining another copy of $L$. Thus
\[
 (\tau\sqcup L)_i=\tau_i=P_i\qquad(1\le i\le q).
\]
Adding $R$ increases only these parts and preserves their weakly
decreasing order. Hence
\[
 (\tau\sqcup L)+R=(P+R)\sqcup L^{\sqcup(j+1)}
 =\widetilde\lambda[j+1].
\]
This also holds when $q=0$, since then $R=\varnothing$.
Apply the step from $0$ to $1$ in Theorem~\ref{thm:main} with
initial pair $(\nu[j],\tau)$. The new outer partition is $\nu[j+1]$
in either parity, giving the required inequality.

If $k=0$, then $j=0$ and $\nu=\varnothing$. Positivity forces
$\lambda=\varnothing$ and the source coefficient is $1$. The next
coefficient is $\langle s_\mu,s_{R\sqcup L}\rangle$. At either endpoint
$R\sqcup L=\mu$. For $0<d<\mu_1$ the largest part of $R\sqcup L$
is $\max(\mu_1-d,d)<\mu_1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:lo}]
Take $\mu=(m)$ in Proposition~\ref{prop:reverse}. Then $L=(d)$,
$R=(u)$ and $a=d=m-u\equiv m+u\pmod 2$. Thus $\nu[j]=\beta_j$
and $\widetilde\lambda[j]=\gamma_j$.
\end{proof}

\end{document}